\documentclass[10pt,twocolumn]{article}
\usepackage[letterpaper,margin=0.72in,columnsep=0.25in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,booktabs,array,tabularx,graphicx}
\IfFileExists{newtxtext.sty}{\usepackage{newtxtext,newtxmath}}{\usepackage{txfonts}}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage{cleveref}
\hypersetup{pdftitle={Interaction range and leakage from a connected Bloch band},pdfauthor={Mark Gladden},pdfsubject={ABPH51-01c, research manuscript}}
\graphicspath{{figures/}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}
\newtheorem{lemma}{Lemma}
\newtheorem{corollary}{Corollary}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\Ran}{Ran}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\T}{\mathbb T}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\dd}{\mathrm d}
\newcommand{\Gmin}{G_{\min}}
\newcommand{\HS}{\mathrm{HS}}
\newcommand{\op}{\mathrm{op}}
\title{Interaction range and leakage from a connected Bloch band}
\author{Mark Gladden\\\small EQP AI, independent research laboratory\\\small\href{https://eqp.ai}{eqp.ai}}
\date{11 November 2026}
\begin{document}
\twocolumn[\maketitle
\begin{abstract}
How small can the off-band Hamiltonian coupling of a microscopic density interaction be at a prescribed range? For two distinguishable particles in a common rank-one band, we express the minimum leakage-to-retained-interaction ratio through a support-restricted pair overlap operator. Squared Hilbert--Schmidt norms are divided by cell count, with no scalar subtraction. At a fixed analytic projector with connected full overlap graph, support $R\Omega$ gives a sharp $R^{-1}$ law governed by the first Dirichlet eigenvalue with tensor $2G_{\min}$, the embedding-relaxed integrated quantum metric. Sharing one coefficient across orbital channels at the same cell displacement instead gives $2G$, with a quantitative control penalty in that fixed convention. Support-uniform finite-torus certificates bound optimal costs and transfer computed designs; logarithmic padding beyond the support diameter suffices to preserve the continuum coefficient. A fixed-band Chern bound coexists with a connected, fixed-gap Chern family having arbitrarily small onsite leakage. Separately, occupation-diagonal interactions in finite connected geometry have scalar retained dynamics if the exactly-one-excluded-particle channel vanishes. For pure fixed-order bosonic interactions with nonscalar retained action, a condensate witnesses absolute coupling of order $N^{k-1/2}$. Established overlap, metric, noise and homogenization methods underlie these particular microscopic design statements. Finite-sum Lean companions verify specified algebraic joins, not the full analytic or physical theorems.
\end{abstract}
\vspace{1.2em}]

\section{Introduction}\label{sec:intro}
A perfectly flat one-particle band need not be preserved by a microscopic density interaction. If every orbital-dependent coefficient within a prescribed range can be chosen, how small can the total off-band coupling be while the retained interaction remains nonzero? Both the norm measuring the coupling and the available coefficients matter.

We study one particle of each of two distinguishable species, retaining the same rank-one projector. The cost is a ratio of Hilbert--Schmidt norms per cell, without subtracting the scalar part of the retained interaction. The finite-support optimum is determined by the top eigenvalue of a compressed pair overlap operator. At large support, its deficit is governed by a Dirichlet eigenvalue with diffusion tensor $2G_{\min}$. Orbital-dependent interaction profiles realize the embedding relaxation defining the minimal integrated quantum metric while leaving the physical band projector fixed.

Huhtinen et al.~\cite{huhtinen} provide a close physical precedent: a Cooper-pair overlap matrix, its second-order optical correction, and the minimal-metric relation under uniform pairing. General embedding minimization is also studied by Wang, Raca, and Simon~\cite{wang}. Ioos et al.~\cite{ioos} develop positive overlap operators, projection noise, spectral optimization, and geometric spectral limits in the Berezin/POVM framework. Here the retained-norm denominator and finite relative-coordinate support select the top eigenvalue of a zero-extended compression; Ioos et al.\ use a variance-normalized spectral gap. The contribution lies in the microscopic optimization and its coefficient, not in a new overlap or noise mechanism.

For the continuum limit, the scalar large-domain nonlocal eigenvalue asymptotic of Garc\'ia-Meli\'an and Rossi~\cite{rossi} is a useful predecessor. More closely, Braides and D'Elia~\cite{braides} treat quadratic energies on connected periodic graphs with finite internal fibers, including compactness, a cell formula, and Dirichlet limits. Their finite-range assumptions do not directly cover our exponential tails. We give the required estimates for this kernel rather than invoke either theorem with different hypotheses.

A second control model fixes one coefficient across all orbitals at the same cell displacement. Its scalar overlap kernel yields the unrelaxed tensor $2G$ and quantifies the cost of withholding orbital-resolved control. This constraint depends on the orbital/cell convention; it is not an embedding-invariant band property. Orbital-independent interaction and raw-metric pair-mass relations already appear in T\"orm\"a, Liang and Peotta~\cite{torma2018}; our comparison concerns the specified support-constrained leakage quotient. We also give explicit finite-torus certificates, handling amplitude aliasing, wrapped support and finite-design transfer without a separate support-cardinality factor.

Theorem~\ref{thm:exact} identifies the exact design cost, and Theorem~\ref{thm:range} gives its fixed-projector range law. A Chern consequence and a connected filtering family distinguish that limit from optimization over changing projectors. Separately, Theorem~\ref{thm:channel} shows that vanishing of the single-excluded-particle channel forces scalar retained dynamics for occupation-diagonal interactions in finite connected geometry. This yields the condensate witness in Theorem~\ref{thm:bosons}. None of these statements bounds every state's leakage or rules out controlled low-energy band projection.

\section{Model and exact optimum}\label{sec:model}
Let $P(k)$ be a rank-one orthogonal projector on $\C^m$, periodic on $\T^\nu=[-\pi,\pi]^\nu$ and analytic in a complex neighborhood of the real torus. We set the cell volume to one and use
\begin{equation}\label{eq:fourierP}
P_{ac}(x)=\int_{\T^\nu}e^{ik\cdot x}P_{ac}(k)\frac{\dd k}{(2\pi)^\nu}.
\end{equation}
The physical overlap graph has vertices $(x,a)\in\Z^\nu\times\{1,\ldots,m\}$ and edges at nonzero projector matrix elements. We require this full infinite graph to be connected. In particular, every retained orbital is active:
\begin{equation}\label{eq:weights}
p_a=\int_{\T^\nu}P_{aa}(k)\frac{\dd k}{(2\pi)^\nu}>0,\qquad \sum_a p_a=1.
\end{equation}
These weights equal the zero-displacement Fourier coefficients $P_{aa}(x=0)$, not the Bloch values $P_{aa}(k=0)$. Connectedness of the finite orbital quotient alone does not suffice.

For one particle of each species, let $Q=P\otimes P$ and
\begin{equation}\label{eq:interaction}
V=\sum_{x,r,a,b}v_{ab}(r)n^\uparrow_{x,a}n^\downarrow_{x+r,b},
\qquad v_{ab}(r)\in\R.
\end{equation}
All $m^2$ orbital channels are available for every allowed $r$. There are no exchange, positivity, or additional linear constraints in the free-control problem. Section~\ref{sec:shared} separately imposes a shared orbital profile. Write $H=QVQ$ and $L=(1-Q)VQ$. Throughout the range theorem, leakage means instantaneous off-band Hamiltonian coupling, not a finite-time lost population or a decay rate. An energy gap can still suppress actual interband excitation in a controlled effective theory. For finite support, define
\begin{equation}\label{eq:ABdef}
\begin{gathered}
A=\norm{VQ}_{\HS/\mathrm{cell}}^2,\qquad B=\norm{H}_{\HS/\mathrm{cell}}^2,\\
\norm{L}_{\HS/\mathrm{cell}}^2=A-B.
\end{gathered}
\end{equation}
Here the square of each norm is the thermodynamic limit of the finite-volume squared Hilbert--Schmidt norm divided by the number of cells. This limit is taken at fixed support. The quotient is an aggregate quadratic measure, not a worst-initial-state ratio. Exponential decay makes the trace sums below absolutely convergent and agrees with periodic-volume limits.

Set $W_{ac}(x)=|P_{ac}(x)|^2$. Idempotence and Hermiticity give
\begin{equation}\label{eq:W}
\sum_{c,x}W_{ac}(x)=p_a,\qquad
W_{ac}(x)=W_{ca}(-x).
\end{equation}
A direct trace expansion yields
\begin{equation}\label{eq:AB}
\begin{aligned}
A(v)&=\sum_{r,a,b}p_ap_bv_{ab}(r)^2,\\
B(v)&=\sum_{r,r',a,b,c,d}v_{ab}(r)C_{ab,cd}(r-r')v_{cd}(r'),\\
C_{ab,cd}(s)&=\sum_xW_{ac}(x)W_{bd}(x+s).
\end{aligned}
\end{equation}
For example, the trace defining $B$ pairs two physical configurations with relative coordinates $r,r'$. Translation of their first particles contributes $W_{ac}(x)$, and that of their second particles contributes $W_{bd}(x+r-r')$, giving the last line.

Let $D_p=\operatorname{diag}(p_a)$ and define
\begin{equation}\label{eq:symbol}
\begin{aligned}
S_{ac}(q)&=\sum_xe^{-iq\cdot x}W_{ac}(x),\\
T(q)&=D_p^{-1/2}S(q)D_p^{-1/2},\\
y_{ab}(r)&=\sqrt{p_ap_b}\,v_{ab}(r).
\end{aligned}
\end{equation}
Then $A=\norm{y}_2^2$, $B=\ip{y}{Ky}$, and
\begin{equation}\label{eq:K}
\widehat K(q)=T(-q)\otimes T(q).
\end{equation}
The sign order follows from the second-minus-first convention in \eqref{eq:interaction}. Indeed, Fourier transforming $C(s)$ gives $S_{ac}(-q)S_{bd}(q)$.

The Schur-product formula
\begin{equation}\label{eq:schur}
S(q)=\int_{\T^\nu}P(k)\circ P(k-q)^T\frac{\dd k}{(2\pi)^\nu}
\end{equation}
proves $S(q)\ge0$. For $u_a=z_a/\sqrt{p_a}$, reversibility gives
\begin{equation}\label{eq:conductance}
\begin{aligned}
z^*[I-T(q)]z&\\
&=\frac12\sum_{a,c,x}W_{ac}(x)|u_a-e^{-iq\cdot x}u_c|^2.
\end{aligned}
\end{equation}
Thus $0\le T(q)\le I$ and $0\le K\le I$.

For a nonempty finite set $\Lambda\subset\Z^\nu$, let $K_\Lambda$ be the compression of $K$ obtained by extending coefficient fields by zero outside $\Lambda$.
\begin{theorem}[Exact support-constrained design]\label{thm:exact}
Under the assumptions above, let $\mu_\Lambda=\lambda_{\max}(K_\Lambda)$. Then $0<\mu_\Lambda<1$ and
\begin{equation}\label{eq:exact}
c_\Lambda^2:=\inf_{\substack{\supp v\subset\Lambda\\ B(v)>0}}
\frac{A(v)-B(v)}{B(v)}
=\frac{1-\mu_\Lambda}{\mu_\Lambda}.
\end{equation}
An optimal coefficient field may be chosen nonnegative. Strict positivity and uniqueness up to scale require irreducibility of $K_\Lambda$.
\end{theorem}
\begin{proof}
The quotient is decreasing in $B/A$, whose maximum is the largest eigenvalue. The real kernel has nonnegative entries, so replacing $y$ by $|y|$ preserves $A$ and cannot decrease $B$. A diagonal entry of $C(0)$ is positive because its $x=0$ term is $p_a^2p_b^2$, giving $\mu_\Lambda>0$.

Equality in \eqref{eq:conductance} propagates compatible phases along every supported edge. Connectedness gives paths from a site to each of its lattice translates; a nonzero equality vector therefore requires $e^{-iq\cdot z}=1$ for all $z\in\Z^\nu$. Only $q=0$ modulo reciprocal periods is possible, and its equality space is spanned by $s=(\sqrt{p_a})_a$. Positivity of $T$ implies that $\widehat K$ has eigenvalue one only at that momentum, with vector $\psi_0=s\otimes s$. A nonzero $\ell^2$ field cannot have Fourier mass on a single point. Hence its energy $\ip{y}{(I-K)y}$ is positive. Finite-dimensional maximization gives $\mu_\Lambda<1$.
\end{proof}
The compression identity $QV^2Q-(QVQ)^2=L^*L$ is the standard positive noise operator in this setting~\cite{ioos}. The denominator in \eqref{eq:exact} is $B$, not a variance or a traceless norm. Broad profiles approaching a scalar interaction in their interior are permitted and will produce the small cost at large range.

\section{Orbital relaxation and the range law}\label{sec:range}
Define the cell Laplacian, first moments, and integrated metric by
\begin{equation}\label{eq:metricdata}
\begin{aligned}
\mathcal L&=D_p-S(0),&
 m_{aj}&=\sum_{c,x}x_jW_{ac}(x),\\
G_{ij}&=\frac12\sum_{a,c,x}x_ix_jW_{ac}(x).
\end{aligned}
\end{equation}
Parseval identifies $G_{ij}$ with the Brillouin average of $\frac12\tr(\partial_iP\partial_jP)$. For offsets $b_a\in\R^\nu$, put
\begin{equation}\label{eq:Gb}
\begin{aligned}
G_b={}&\frac12\sum_{a,c,x}W_{ac}(x)\\
&\times(x+b_c-b_a)(x+b_c-b_a)^T.
\end{aligned}
\end{equation}
This is the integrated metric of $P_b(k)=e^{ik\cdot b}P(k)e^{-ik\cdot b}$. Noninteger offsets give twisted boundary identifications, which are allowed when interpreting this embedding change.

The quotient graph is connected, so $\ker\mathcal L$ consists of constants. Reversibility gives $\sum_a m_{aj}=0$. Expanding \eqref{eq:Gb} and completing the square gives, with $b$ an $m\times\nu$ matrix,
\begin{equation}\label{eq:minmetric}
\begin{aligned}
\mathcal Lb&=m,\qquad \Gmin=G-m^T\mathcal L^+m,\\
G_{b'}&=\Gmin+(b'-b)^T\mathcal L(b'-b).
\end{aligned}
\end{equation}
Thus one choice minimizes every directional quadratic form simultaneously. The offsets are unique modulo a common translation. This is the familiar minimal-metric relaxation~\cite{huhtinen,wang}.

\begin{theorem}[Fixed-projector interaction-range law]\label{thm:range}
Fix $P$ as in Section~\ref{sec:model}. Let $\Omega\subset\R^\nu$ be a bounded connected Lipschitz domain containing the origin, set $\Lambda_R=(R\Omega)\cap\Z^\nu$, and write $c_R=c_{\Lambda_R}$. Then $\Gmin$ is positive definite and, with $D=2\Gmin$,
\begin{equation}\label{eq:range}
\lim_{R\to\infty}R c_R
=\sqrt{\lambda_1(-\nabla\cdot D\nabla,\Omega)}.
\end{equation}
The eigenvalue has homogeneous Dirichlet boundary conditions. The thermodynamic limit precedes $R\to\infty$, and $P$ is fixed in both the asymptotic coefficient and all estimates below.
\end{theorem}

\subsection{Acoustic curvature and coercivity}\label{sec:curvature}
Let $\tau(q)$ denote the largest eigenvalue of $T(q)$. At zero it is simple with unit vector $s$. Analytic perturbation and the real symmetry $T(-q)=\overline{T(q)}$ imply that its first-order eigenvector change may be chosen purely imaginary. Every such tangent has the form $-is_a(q\cdot b_a)$, modulo a scalar phase. A real tangent has positive optical quadratic cost and no coupling to the imaginary derivative of the symbol; it cannot improve the second-order minimum. Substitution in \eqref{eq:conductance} gives exactly the quadratic minimization \eqref{eq:Gb}. Hence
\begin{equation}\label{eq:curvature}
\begin{aligned}
\tau(q)&=1-q^T\Gmin q+O(|q|^4),\\
\mu(q)&=\tau(-q)\tau(q)
       =1-q^TDq+O(|q|^4).
\end{aligned}
\end{equation}
The absence of odd terms follows from $\tau(-q)=\tau(q)$. The pair eigenvector to first order is
\begin{equation}\label{eq:pairphase}
\psi_{ab}(q)=\sqrt{p_ap_b}\,e^{iq\cdot(b_a-b_b)}+O(|q|^2).
\end{equation}
Only this local branch is needed; no global eigenvector gauge is assumed.

If $\xi^T\Gmin\xi=0$, each supported jump in \eqref{eq:Gb} satisfies $\xi\cdot(x+b_c-b_a)=0$. Along a graph path the offsets telescope. A path to a translate by $z$ then gives $\xi\cdot z=0$ for every integer $z$, so $\xi=0$. Thus $D>0$.

Put $\mathcal H(q)=I-\widehat K(q)$ and $h(q)=\lambda_{\min}\mathcal H(q)$. Near zero, simplicity and \eqref{eq:curvature} give $h(q)=q^TDq+O(|q|^4)$. Away from zero, the no-equality argument in Theorem~\ref{thm:exact} and compactness give a positive gap. Consequently there is a fixed-$P$ constant $a>0$ such that
\begin{equation}\label{eq:coercive}
\mathcal H(q)\ge a\sum_{j=1}^{\nu}\sin^2(q_j/2)\,I.
\end{equation}
No bound uniform over changing projectors is asserted.

\subsection{A normalized recovery sequence}\label{sec:recovery}
For real $f\in C_c^\infty(\Omega)$, set $\beta_{ab}=b_a-b_b$ and
\begin{equation}\label{eq:recovery}
y_{R,ab}(r)=R^{-\nu/2}\sqrt{p_ap_b}
 f\big((r+\beta_{ab})/R\big).
\end{equation}
For sufficiently large $R$ the support lies in $\Lambda_R$. Riemann sums give $\norm{y_R}_2^2\to\int f^2$, since $\sum_{ab}p_ap_b=1$.

Write $i=(a,b)$, $j=(c,d)$ and $v_i=y_i/\sqrt{p_ap_b}$. The energy is the conductance form
\begin{equation}\label{eq:pairenergy}
\begin{aligned}
\mathcal E(y)&=\ip{y}{(I-K)y}\\
&=\frac12\sum_{r,s,i,j}C_{ij}(s)|v_i(r)-v_j(r-s)|^2.
\end{aligned}
\end{equation}
For \eqref{eq:recovery}, the corrected displacement is
\begin{equation}\label{eq:pairjump}
\begin{aligned}
s+\beta_{ab}-\beta_{cd}
={}&[x+s+b_d-b_b]\\
 &-[x+b_c-b_a].
\end{aligned}
\end{equation}
Under the total sum, the two bracketed jumps have independent weights $W_{bd}(x+s)$ and $W_{ac}(x)$. Each has total weight one, mean zero, and second-moment tensor $2\Gmin$. Their difference has second moment $4\Gmin$; the factor $1/2$ in \eqref{eq:pairenergy} leaves $D=2\Gmin$.

Taylor expansion at each fixed jump therefore gives
\begin{equation}\label{eq:recoverylimit}
R^2\mathcal E(y_R)\longrightarrow
\int_\Omega\nabla f(x)^TD\nabla f(x)\,\dd x.
\end{equation}
To justify summing the limit, write a difference of $f$ as the integral of its gradient along the connecting segment and use Jensen's inequality. The shifted lattice sums of $|\nabla f|^2$, multiplied by $R^{-\nu}$, are uniformly bounded over the shift and $R\ge1$. Thus each jump's contribution is bounded by a constant times $|s+\beta_i-\beta_j|^2C_{ij}(s)$. This sequence is summable by exponential decay. Dominated convergence proves \eqref{eq:recoverylimit} without a range truncation. Normalize $y_R$ and use density of $C_c^\infty(\Omega)$ in $H_0^1(\Omega)$ to obtain the Rayleigh limsup.

\subsection{Interpolation and optical collapse}\label{sec:compactness}
Let $y_R$ be a real normalized minimizer of $\mathcal E$ on $\Lambda_R$, extended by zero, and put $\mathcal E_R=\mathcal E(y_R)$. The recovery bound gives $\mathcal E_R=O(R^{-2})$. Choose $R_j\to\infty$ such that
\begin{equation}\label{eq:liminfsequence}
R_j^2\mathcal E_{R_j}\longrightarrow
\ell_*:=\liminf_{R\to\infty}R^2\mathcal E_R.
\end{equation}
The lower-bound argument uses this sequence; write its index as $R$ below, including after further subsequence extraction. Its scaled energies still converge to $\ell_*$. With discrete Fourier measure $\dd q/(2\pi)^\nu$, \eqref{eq:coercive} implies
\begin{equation}\label{eq:differences}
\sum_{r,j}|y_R(r+e_j)-y_R(r)|^2
\le\frac4a\mathcal E_R=O(R^{-2}).
\end{equation}
Define the step function
\begin{equation}\label{eq:step}
F_R(x)=R^{\nu/2}y_R(r),\quad
x\in(r+[0,1)^\nu)/R.
\end{equation}
Its $L^2$ norm is exactly one. On a fixed simplicial triangulation of each rescaled lattice cube, let $I_R$ have nodal values $R^{\nu/2}y_R(r)$. The finite-element estimates are
\begin{equation}\label{eq:interpolation}
\begin{aligned}
\norm{\nabla I_R}_{L^2}^2
&\le C R^2\sum_{r,j}|\Delta_jy_R(r)|^2,\\
\norm{I_R-F_R}_{L^2}^2
&\le C\sum_{r,j}|\Delta_jy_R(r)|^2.
\end{aligned}
\end{equation}
On a unit simplex these follow from linearity, norm equivalence in its finite-dimensional affine space, and expressing diagonal differences as sums of coordinate-edge differences. Rescaling and summing gives precisely the displayed powers of $R$.

The interpolants are bounded in $H^1$ and supported in a collar of $\overline\Omega$ of thickness $O(R^{-1})$, including for nonconvex $\Omega$. All supports lie in a fixed bounding box. Rellich compactness gives, along a subsequence, $F_R\to F$ strongly in $L^2$ and $I_R\rightharpoonup F$ weakly in $H^1$. The limit vanishes almost everywhere outside $\Omega$. The zero-extension characterization for Lipschitz domains gives $F\in H_0^1(\Omega;\C^{m^2})$, with norm one.

It remains to show that only one internal component survives. Let $\Pi(q)$ be the acoustic spectral projector near zero and $\Pi_0=|\psi_0\rangle\langle\psi_0|$. The optical gap and analyticity give
\begin{equation}\label{eq:optical}
\begin{aligned}
\norm{(I-\Pi(q))z}^2&\le\gamma^{-1}z^*\mathcal H(q)z,\\
\norm{\Pi(q)-\Pi_0}&\le C|q|.
\end{aligned}
\end{equation}
Together with \eqref{eq:coercive}, these imply $\norm{(I-\Pi_0)z}^2\le C z^*\mathcal H(q)z$ near zero. Away from zero the same bound follows from the positive gap of $\mathcal H$. Integrating gives
\begin{equation}\label{eq:opticalcollapse}
\norm{(I-\Pi_0)y_R}_2^2\le C\mathcal E_R=O(R^{-2}).
\end{equation}
Step interpolation preserves this norm. Hence $F=\psi_0 f$ for a real $f\in H_0^1(\Omega)$ with $\norm{f}_{L^2}=1$.

\subsection{Bounded Fourier windows and the lower bound}\label{sec:fourier}
Use the continuous transform $\widehat f(\xi)=\int e^{-i\xi\cdot x}f(x)\,\dd x$, with Plancherel measure $\dd\xi/(2\pi)^\nu$. The step function satisfies the exact identity
\begin{equation}\label{eq:stepfourier}
\begin{aligned}
\widehat F_R(\xi)&=s_{\rm cell}(\xi/R)Y_R(\xi),\\
Y_R(\xi)&=R^{-\nu/2}\widehat y_R(\xi/R),\\
s_{\rm cell}(q)&=\int_{[0,1)^\nu}e^{-iq\cdot t}\,\dd t.
\end{aligned}
\end{equation}
On each fixed ball $B_M\subset\R^\nu$, $s_{\rm cell}(\xi/R)$ converges uniformly to one and is bounded away from zero for large $R$. Plancherel and the strong $L^2$ convergence of $F_R$ yield
\begin{equation}\label{eq:Ylimit}
Y_R\longrightarrow\psi_0\widehat f
\quad\hbox{strongly in }L^2(B_M).
\end{equation}
For large $R$, this ball lies inside the dilated principal Brillouin zone, so no Fourier aliases enter this step.

Nonnegativity and $\mathcal H(q)\ge h(q)I$ give
\begin{equation}\label{eq:window}
R^2\mathcal E_R\ge
\int_{B_M}R^2h(\xi/R)|Y_R(\xi)|^2
\frac{\dd\xi}{(2\pi)^\nu}.
\end{equation}
On this bounded window, $R^2h(\xi/R)\to\xi^TD\xi$ uniformly. Equation~\eqref{eq:Ylimit} therefore permits passage to the limit in the integral along the selected sequence. Its energy limit is the global liminf $\ell_*$. Only then taking $M\to\infty$ gives
\begin{equation}\label{eq:liminf}
\begin{aligned}
\ell_*
&\ge\int_{\R^\nu}\xi^TD\xi|\widehat f(\xi)|^2
\frac{\dd\xi}{(2\pi)^\nu}\\
&=\int_\Omega\nabla f^TD\nabla f
\ge\lambda_1(-\nabla\cdot D\nabla,\Omega).
\end{aligned}
\end{equation}
This matches the recovery bound. Since $\mathcal E_R=1-\mu_R$ and $\mu_R\to1$, \eqref{eq:exact} proves Theorem~\ref{thm:range}. No convergence rate for a general Lipschitz boundary is claimed.

\subsection{An exact phase-model illustration}\label{sec:example}
In one dimension take
\begin{equation}\label{eq:phaseband}
u(k)=\begin{pmatrix}\sqrt p\\\sqrt{1-p}\,e^{i(\ell k+a\sin k)}\end{pmatrix},
\qquad P(k)=u(k)u(k)^*,
\end{equation}
where $0<p<1$ and $\ell\in\Z$. Direct differentiation gives
\begin{equation}\label{eq:examplemetric}
G=p(1-p)(\ell^2+a^2/2),\qquad
\Gmin=p(1-p)a^2/2.
\end{equation}
The minimizing relative orbital offset cancels $\ell$. For $0<|a|<1$, every integer-order Bessel coefficient $J_n(a)$ is nonzero: for $a>0$ the alternating defining series for $J_n(a)$, $n\ge0$, has strictly decreasing terms and positive sum, and negative orders or $a$ follow by parity. Thus the off-diagonal overlap has all displacement weights and the full graph is connected. At $a=0$ it consists of shifted dimers; $\Gmin=0$ despite nonzero raw $G$ when $\ell\ne0$.

For $\Omega=(-1,1)$, Theorem~\ref{thm:range} gives
\begin{equation}\label{eq:1dcoefficient}
\lim_R R c_R=\frac{\pi|a|\sqrt{p(1-p)}}2.
\end{equation}
Figure~\ref{fig:metric} uses only the exact formulas. It illustrates why an unrelaxed metric cannot be the coefficient of unrestricted orbital-resolved design.
\begin{figure}[tb]
\centering\includegraphics[width=\columnwidth]{metric_corrector.pdf}
\caption{Exact integrated metrics in \eqref{eq:phaseband} at $p=0.3$, $a=0.7$. Changing the integer phase winding changes $G$, while $G_{\min}=0.05145$ and the range coefficient $0.5038805\ldots$ remain fixed. Markers give the exact values from \eqref{eq:examplemetric}; connecting segments guide the eye. These are not numerical eigenvalue estimates.}\label{fig:metric}
\end{figure}

\section{Orbital-independent coefficient control}\label{sec:shared}
Suppose the same coefficient is applied in every orbital channel at a given cell displacement:
\begin{equation}\label{eq:sharedconstraint}
v_{ab}(r)=v(r),\qquad
U(x)=\sum_{a,c}|P_{ac}(x)|^2.
\end{equation}
This constraint is imposed in a \emph{fixed orbital and cell convention}. Orbital-dependent cell relabeling changes its physical meaning. It is different from constraining coefficients by the physical distances between orbitals. The raw-metric relation for orbital-independent interactions has precedents in flat-band pair-mass calculations~\cite{torma2018}; the quantity optimized here is the support-constrained Hilbert--Schmidt ratio.

\begin{theorem}[Shared-profile design]\label{thm:sharedexact}
The constrained forms reduce to
\begin{align}
 A_{\mathrm{sc}}(v)&=\sum_r v(r)^2,\nonumber\\
 B_{\mathrm{sc}}(v)&=\sum_{r,r'}v(r)C_{\mathrm{sc}}(r-r')v(r'),\label{eq:scalarforms}\\
 C_{\mathrm{sc}}(s)&=\sum_xU(x)U(x+s).\nonumber
\end{align}
For nonempty finite support $\Lambda$, the corresponding compressed convolution has largest eigenvalue $\mu_{\mathrm{sc},\Lambda}$ with
\begin{equation}\label{eq:scalarexact}
 m^{-2}\le\mu_{\mathrm{sc},\Lambda}<1,\qquad
 c_{\mathrm{sc},\Lambda}^2=\frac{1-\mu_{\mathrm{sc},\Lambda}}{\mu_{\mathrm{sc},\Lambda}}.
\end{equation}
An optimum exists and may be nonnegative. Moreover,
$\mu_{\mathrm{sc},\Lambda}\le\mu_\Lambda$ and
$c_{\mathrm{sc},\Lambda}\ge c_\Lambda$.
\end{theorem}
\begin{proof}
The incoming normalization uses $(\sum_a p_a)^2=1$. Summing the retained kernel over all four orbitals factors into the two sums in \eqref{eq:scalarforms}. Idempotence and Hermiticity show that $U$ is an even, exponentially decaying probability kernel, with
\[
 U(0)\ge\sum_a p_a^2\ge1/m.
\]
Its displacement support generates $\Z^\nu$: a path in the full physical graph from $(0,a_0)$ to $(z,a_0)$ expresses any $z$ as a sum of supported displacements.

The scalar symbol is $\widehat U(q)^2=|\widehat U(q)|^2$, between zero and one. Equality to one requires all nonzero-mass phases to agree. Since $U(0)>0$, that common phase is one, and lattice generation forces $q=0$ modulo reciprocal periods. The Fourier-singleton argument of Theorem~\ref{thm:exact} gives strictness after finite compression. A single-site trial gives $\mu_{\mathrm{sc},\Lambda}\ge C_{\mathrm{sc}}(0)\ge U(0)^2$. The ratio and nonnegative optimizer follow as before. Restricting an admissible family cannot improve its optimum, giving the comparison. Irreducibility of the compression would be a separate requirement for uniqueness.
\end{proof}

\begin{theorem}[Unrelaxed range coefficient]\label{thm:sharedrange}
Under the domain assumptions of Theorem~\ref{thm:range}, at fixed projector and orbital convention,
\begin{align}
\lim_{R\to\infty}R^2(1-\mu_{\mathrm{sc},\Lambda_R})
 &=\lambda_1(-\nabla\cdot(2G)\nabla,\Omega),\label{eq:sharedlambda}\\
\lim_{R\to\infty}R c_{\mathrm{sc},\Lambda_R}
 &=\sqrt{\lambda_1(-\nabla\cdot(2G)\nabla,\Omega)}.\nonumber
\end{align}
\end{theorem}
\begin{proof}
The second moment of $U$ is $2G$, so evenness and exponential decay give
\[
 \widehat U(q)=1-q^TGq+O(|q|^4),\qquad
 1-\widehat U(q)^2=2q^TGq+O(|q|^4).
\]
Lattice generation makes $G$ positive definite. The unique zero of the energy symbol and compactness away from zero give
\[
 1-\widehat U(q)^2\ge a_0\sum_j\sin^2(q_j/2)
\]
for a fixed-projector $a_0>0$. This is a scalar probability-kernel argument, not a specialization to a one-orbital rank-one Bloch projector.

The energy is
\[
 \mathcal E_{\mathrm{sc}}(v)=\frac12\sum_{r,s}C_{\mathrm{sc}}(s)
 |v(r)-v(r-s)|^2.
\]
The correlation's second moment is $4G$, since it is the difference of two independent zero-mean $U$-displacements. Sampling $R^{-\nu/2}f(r/R)$ for $f\in C_c^\infty(\Omega)$ therefore gives the limsup with tensor $2G$. Jensen's inequality for the difference integral and uniformly bounded shifted gradient Riemann sums dominate each contribution by a constant times $|s|^2C_{\mathrm{sc}}(s)$, which is summable.

For normalized minimizers along a global-liminf sequence, the recovery bound and coercivity give discrete differences $O(R^{-2})$. The scalar step/affine interpolation estimates \eqref{eq:interpolation} then yield a strong $L^2$ limit $f\in H_0^1(\Omega)$ of norm one, supported by the same shrinking-collar and Lipschitz zero-extension argument. No internal optical-collapse step is needed. With $Y_R=R^{-\nu/2}\widehat v_R(\xi/R)$, the exact step multiplier \eqref{eq:stepfourier} gives strong convergence to $\widehat f$ on each fixed Fourier ball. Nonnegative energy outside that ball may be dropped. On the ball, the scaled symbol converges uniformly to $\xi^T(2G)\xi$, so the fixed-window lower bound followed by increasing the ball gives the Dirichlet liminf. This proves \eqref{eq:sharedlambda}; $\mu_{\mathrm{sc},\Lambda_R}\to1$ converts it to the leakage limit. No rate or optimizer-vector convergence is asserted.
\end{proof}

\subsection{A quantitative control penalty}
Write $M=G-\Gmin=m^T\mathcal L^+m\ge0$, using the first-moment matrix $m$ in \eqref{eq:metricdata}. Let $e_i$ be orthonormal eigenvectors of $M$, with eigenvalues $\rho_i\ge0$, and let
\[
 w_i=\sup_{x\in\Omega}e_i\cdot x-\inf_{x\in\Omega}e_i\cdot x>0.
\]
\begin{corollary}[Directional-width penalty]\label{cor:controlpenalty}
The limiting squared-cost difference obeys
\begin{align}
\lim_{R\to\infty}R^2(c_{\mathrm{sc},\Lambda_R}^2-c_{\Lambda_R}^2)
 &=\lambda_1(2G,\Omega)-\lambda_1(2\Gmin,\Omega)\nonumber\\
 &\ge2\pi^2\sum_i\frac{\rho_i}{w_i^2},\label{eq:controlpenalty}
\end{align}
where $\lambda_1(D,\Omega)$ abbreviates $\lambda_1(-\nabla\cdot D\nabla,\Omega)$. The asymptotic penalty is positive exactly when $M\ne0$. This is not an equality criterion at every finite support.
\end{corollary}
\begin{proof}
Extend $f\in H_0^1(\Omega)$ by zero to each containing slab. One-dimensional Dirichlet Poincar\'e on slices gives $\|\partial_{e_i}f\|_2^2\ge\pi^2\|f\|_2^2/w_i^2$, without convexity of $\Omega$. Expand $2G=2\Gmin+2\sum_i\rho_i e_ie_i^T$, sum these inequalities and minimize the Rayleigh quotient. The two range laws give the limit. If $M=0$, the operators coincide.
\end{proof}
In a one-dimensional interval of length $\ell$, the gap is exactly $2\pi^2(G-\Gmin)/\ell^2$, and the ratio of unsquared costs tends to $\sqrt{G/\Gmin}$.

\subsection{A connected analytic family and a convention control}\label{sec:blaschke}
Let $0<a<1$, $z=e^{ik}$, and
\begin{equation}\label{eq:blaschke}
 f_a(z)=\frac{z-a}{1-az},\qquad
 u(k)=\frac1{\sqrt2}(1,f_a(e^{ik}))^T,\qquad P=uu^*.
\end{equation}
The projector is analytic and rank one, with $p_1=p_2=1/2$. Its off-diagonal Fourier amplitudes are $-a/2$ at zero and $(1-a^2)a^{n-1}/2$ at positive $n$, with the other channel reflected. The nonzero zero-displacement and nearest-cell edges make the full graph connected. For $q=a^2$,
\begin{align}
 U(0)&=(1+q)/2,&U(\pm n)&=(1-q)^2q^{n-1}/4,\nonumber\\
 G&=\frac{1+q}{4(1-q)},&\Gmin&=\frac{q}{2(1-q)},\label{eq:blaschkemetrics}\\
 m&=(1,-1)^T/4,&\mathcal L&=\tfrac14
 \begin{pmatrix}1&-1\\-1&1\end{pmatrix}.\nonumber
\end{align}
Thus $G-\Gmin=1/4$ and the limiting squared-cost ratio is $(1+q)/(2q)$: it is $5$ at $a=1/3$ and $5/2$ at $a=1/2$. These are asymptotic factors, not finite-support measurements.

Replacing the second orbital component by $e^{i\ell k}f_a(e^{ik})$, for integer $\ell$, gives
\begin{equation}\label{eq:conventioncontrol}
 \begin{aligned}
 G_\ell&=G+\ell/2+\ell^2/4,\qquad G_{\min,\ell}=\Gmin,\\
 m_\ell&=(1+\ell)(1,-1)^T/4.
 \end{aligned}
\end{equation}
At $\ell=-1$ the raw and relaxed coefficients coincide. Reimposing \eqref{eq:sharedconstraint} after this relabeling changes the admissible physical interactions. The penalty is therefore a control comparison in a fixed convention, not new intrinsic band geometry. Divergence of the ratio as $a\to0$ concerns a changing family approaching disconnected dimers; it supplies no uniform fixed-projector bound.

\begin{figure*}[t]
\centering
\includegraphics[width=0.98\textwidth]{orbital_control.pdf}
\caption{Orbital control in the fixed Blaschke convention of Eq.~\eqref{eq:blaschke}. Left: exact analytic diffusion coefficients. Right: the interval-domain limiting squared-cost ratio (dashed) and independently bracketed finite-support ratios for $\Lambda=\{-2,-1,0,1,2\}$ (points with certified intervals). The finite points are not observations of the continuum limit. Relabeling the second orbital by $\ell=-1$ changes the shared-control constraint and removes the asymptotic penalty; these curves do not define an embedding-invariant quantity.}
\label{fig:orbitalcontrol}
\end{figure*}

\section{Periodic realizations and certified designs}\label{sec:certificates}
Finite-volume computation must periodize projector amplitudes before taking their squared magnitudes. This distinction matters even when an incorrect kernel happens to have the correct top eigenvalue. We first identify the exact periodic forms, then compare them with the infinite-volume support problem. The estimates combine standard Fourier-aliasing, Young and weighted row-sum methods~\cite{trefethen2014}; they are explicit certificates for the present design objective.

\subsection{Exact periodic trace reduction}\label{sec:periodic}
Let $G_L=(\Z/L\Z)^\nu$, $N_L=L^\nu$, and let $P_L$ be the sampled projector with kernel
\begin{equation}\label{eq:PL}
 P^L_{ac}([x])=\frac1{N_L}\sum_{k\in(2\pi/L)G_L}e^{ik\cdot x}P_{ac}(k)
 =\sum_{z\in\Z^\nu}P_{ac}(x+Lz).
\end{equation}
Write $p_a^L=P_{aa}^L(0)$, $W_{ac}^L=|P_{ac}^L|^2$, and $Q_L=P_L\otimes P_L$. The real interaction has diagonal value $v_{ab}(r)$ on configuration $((x,a),(x+r,b))$. Its exact per-cell forms are
\begin{align}
 A_L&=N_L^{-1}\|V_LQ_L\|_{\HS}^2
 =\sum_{r,a,b}p_a^Lp_b^Lv_{ab}(r)^2,\label{eq:AL}\\
 B_L&=N_L^{-1}\|Q_LV_LQ_L\|_{\HS}^2\nonumber\\
 &=\sum_{r,r',a,b,c,d}v_{ab}(r)C^L_{ab,cd}(r-r')v_{cd}(r'),\label{eq:BL}\\
 C^L_{ab,cd}(s)&=\sum_{x\in G_L}W^L_{ac}(x)W^L_{bd}(x+s).\nonumber
\end{align}
\begin{equation}\label{eq:finiteleak}
 N_L^{-1}\|(1-Q_L)V_LQ_L\|_{\HS}^2=A_L-B_L.
\end{equation}
Indeed, the two trace sums are $\sum_\alpha v_\alpha^2(Q_L)_{\alpha\alpha}$ and $\sum_{\alpha,\beta}v_\alpha v_\beta|(Q_L)_{\alpha\beta}|^2$. For first-particle displacement $x-y=t$, the latter kernel is $W^L_{ac}(t)W^L_{bd}(t+r-r')$. Exactly $N_L$ translations realize each $t$. Orthogonal decomposition of $V_LQ_L$ proves \eqref{eq:finiteleak}. This imposes translation sharing on complete physical configurations; a coordinate support mask alone does not establish this reduction.

When $p_a^L>0$ and $\Lambda$ is injective modulo $L$, normalize the compressed $C^L$ by diagonal entries $p_a^Lp_b^L$ and denote its top eigenvalue by $\mu_{L,\Lambda}$. The finite spectral theorem and \eqref{eq:finiteleak} give
\begin{equation}\label{eq:finiteoptimum}
 m^{-2}\le\mu_{L,\Lambda}\le1,\qquad
 c_{L,\Lambda}^2=\mu_{L,\Lambda}^{-1}-1.
\end{equation}
For the lower bound choose the largest $p_a^L\ge1/m$ and a single coefficient $(r,a,a)$; the $x=0$ term of the diagonal kernel yields Rayleigh value at least $(p_a^L)^2$. Nonnegative coefficients attain an optimum.

For all sufficiently large $L$, the sampled physical graph is connected. To see this, select finitely many nonzero edge types in paths joining a reference orbital to every orbital and every unit lattice translate. Their amplitudes survive sampling for large $L$, and their translated quotient paths connect the torus. Positive diagonal entries then let the pair graph move either coordinate while the other stays fixed. If leakage vanishes, Hermiticity gives $[V_L,Q_L]=0$, so the diagonal values are constant on this graph. Proper relative support omits a configuration and forces that constant to zero. Thus $\mu_{L,\Lambda}<1$ for proper support once the selected edges survive. Full torus support instead permits $V_L=I$ and zero leakage.

\subsection{A support-uniform form bound}
Let $d_\Lambda=\max_{r,r'\in\Lambda}\|r-r'\|_\infty<L$ and $g=L-d_\Lambda\ge1$. For centered representatives $F_L$, put
\begin{align}
 M_{ac}&=\sum_x|P_{ac}(x)|,&
 T_{ac}(L)&=\sum_{x\notin F_L}|P_{ac}(x)|.\nonumber
\end{align}
Let $\widetilde W^L$ be the periodization of $W$, and choose certified nonnegative bounds
\begin{equation}\label{eq:aliasbudget}
 \|W^L_{ac}-\widetilde W^L_{ac}\|_1\le e_{ac},\quad
 E_a=\sum_c e_{ac},\quad e=\max_a E_a/p_a.
\end{equation}
The choice $e_{ac}=2M_{ac}T_{ac}(L)$ always works: expand the cross terms between distinct aliases and bound their total by $2(M-T)T+T^2\le2MT$.

Define
\begin{align}
 \beta(g)&=\max_{a,b}\frac{\displaystyle\sum_{c,d}\sum_{\|t\|_\infty\ge g}C_{ab,cd}(t)}{p_ap_b},\label{eq:wrapbudget}\\
 \eta&=\max_a\frac{|p_a^L-p_a|}{p_a}<1,\qquad
 \epsilon=2e+e^2+\beta(g).\nonumber
\end{align}
Here $0\le\beta\le1$ because the full correlation row mass is $p_ap_b$.
\begin{theorem}[Support-uniform certificate]\label{thm:uniformcertificate}
For every real coefficient vector on $\Lambda$,
\begin{equation}\label{eq:uniformforms}
 (1-\eta)^2A\le A_L\le(1+\eta)^2A,\qquad
 |B_L-B|\le\epsilon A.
\end{equation}
Consequently,
\begin{align}
\max\{m^{-2},(1-\eta)^2\mu_{L,\Lambda}-\epsilon\}
 &\le\mu_\Lambda,\nonumber\\
\mu_\Lambda&\le
\min\{1,(1+\eta)^2\mu_{L,\Lambda}+\epsilon\}.\label{eq:muinterval}
\end{align}
These errors contain no separate factor $|\Lambda|$.
\end{theorem}
\begin{proof}
The denominator comparison is entrywise. Write $w_{ac}=\sum_xW_{ac}(x)$, so $\sum_cw_{ac}=p_a$. Periodization commutes with correlation. Young's inequality gives
\[
 \|C^L_{ab,cd}-\widetilde C^L_{ab,cd}\|_1
 \le e_{ac}(w_{bd}+e_{bd})+w_{ac}e_{bd}.
\]
For a fixed row $r$, the residues $[r-r']$ are distinct. Sum over those residues and over $c,d$ to bound the alias row error by
\[
 E_ap_b+p_aE_b+E_aE_b\le(2e+e^2)p_ap_b.
\]
For the remaining difference, each wrapped argument $t=r-r'+Lz$, $z\ne0$, has infinity norm at least $g$. The map $(r',z)\mapsto t$ is injective: equality would make $r'-r''$ a multiple of $L$ in each coordinate, but its infinity norm is less than $L$. Thus the summed wrap row is bounded by $\beta(g)p_ap_b$ without a support multiplicity.

The difference matrix $\Delta$ is symmetric. With combined index $i=(r,a,b)$ and $D_i=p_ap_b$, its rows satisfy $\sum_j|\Delta_{ij}|\le\epsilon D_i$. Therefore
\[
 |v^T\Delta v|\le\frac12\sum_{ij}|\Delta_{ij}|(v_i^2+v_j^2)
 \le\epsilon\sum_iD_iv_i^2.
\]
Maximizing the Rayleigh inequalities yields \eqref{eq:muinterval}. The infinite lower clipping $m^{-2}$ follows from the same diagonal trial as in \eqref{eq:finiteoptimum}; the upper clipping is the projection contraction.
\end{proof}
More general support shapes need only distinct residues and a certified lower bound $g$ on nonzero wrapped differences; $L>d_\Lambda$ is convenient, not necessary.

For a certified finite eigenvalue interval, substitute its lower and upper endpoints in the corresponding sides of \eqref{eq:muinterval}. If $0<\ell\le\mu_\Lambda\le u\le1$, then
\begin{equation}\label{eq:costcertificate}
 1/u-1\le c_\Lambda^2\le1/\ell-1.
\end{equation}
In particular, $u<1$ certifies strict infinite-volume leakage; it is not inferred from finite strictness and convergence. Both optimal fractions are at least $m^{-2}$, so
\begin{align}
 |\mu_{L,\Lambda}-\mu_\Lambda|&\le\epsilon+2\eta+\eta^2,\nonumber\\
 |c_{L,\Lambda}^2-c_\Lambda^2|&\le m^4(\epsilon+2\eta+\eta^2).\label{eq:coststability}
\end{align}

\subsection{Transfer of a computed interaction}
For a nonzero finite design with $q_L=B_L/A_L$, its infinite value $q=B/A$ satisfies
\begin{equation}\label{eq:designtransfer}
 (1-\eta)^2q_L-\epsilon\le q\le(1+\eta)^2q_L+\epsilon.
\end{equation}
This follows from $B/A=q_L(A_L/A)+(B-B_L)/A$ and $q_L\ge0$. If $0\le\mu_{L,\Lambda}-q_L\le s$, put
\[
 \ell_v=(1-\eta)^2q_L-\epsilon,\quad
 r_v=4\eta+2\epsilon+s(1-\eta)^2.
\]
Then $\mu_\Lambda-q\le r_v$. Whenever $\ell_v>0$,
\begin{equation}\label{eq:designcost}
 0\le(q^{-1}-1)-c_\Lambda^2\le m^2r_v/\ell_v.
\end{equation}
Indeed, the difference is $(\mu_\Lambda-q)/(q\mu_\Lambda)$. Set $s=0$ for an exact finite optimizer. These are objective-value guarantees, not bounds on distance between coefficient vectors.

\subsection{Explicit analytic tails and logarithmic padding}
Assume a justified Fourier envelope $|P_{ac}(x)|\le H e^{-\alpha\|x\|_1}$ with $\alpha>0$, and set $p_* =\min_a p_a$. For $q_0=e^{-\alpha}$ and $S_0=(1+q_0)/(1-q_0)$,
\begin{align}
 M_{ac}&\le HS_0^\nu,\nonumber\\
 T_{ac}(L)&\le\frac{2H\nu}{1-q_0}q_0^{\lceil L/2\rceil}S_0^{\nu-1},\label{eq:basictail}\\
 \eta&\le\frac H{p_*}\left[
 \left(\frac{1+q_0^L}{1-q_0^L}\right)^\nu-1\right].\nonumber
\end{align}
For sharper bounds use the exact one-dimensional identity
\begin{equation}\label{eq:convexp}
 \sum_{x\in\Z}q^{|x|+|x+t|}
 =q^{|t|}\left(|t|+\frac{1+q^2}{1-q^2}\right),\quad 0<q<1.
\end{equation}
It follows by separating the interval between $0$ and $-t$ from the two outer geometric tails. Set $q_2=e^{-2\alpha}$, $h_2=(1+q_2^2)/(1-q_2^2)$ and $S_2=(1+q_2)/(1-q_2)$. Then
\[
 C_{ab,cd}(t)\le H^4\prod_j q_2^{|t_j|}(|t_j|+h_2).
\]
The full one-dimensional sum is $S_2^2$. A coordinate union bound gives
\begin{equation}\label{eq:sharptail}
\begin{split}
\beta(g)\le\min\bigg\{1,\ &\frac{2m^2H^4\nu}{p_*^2}S_2^{2\nu-2}q_2^g\\
&\times\left[\frac{g+h_2}{1-q_2}+\frac{q_2}{(1-q_2)^2}\right]\bigg\}.
\end{split}
\end{equation}
Thus $\beta(g)=O((g+1)e^{-2\alpha g})$.

The amplitude-alias bound can also be sharpened. Ordered cross terms reindex exactly as
\[
 \|W^L_{ac}-\widetilde W^L_{ac}\|_1
 \le\sum_{z\ne0}\sum_x|P_{ac}(x)||P_{ac}(x+Lz)|.
\]
With $h_1=(1+q_0^2)/(1-q_0^2)$, $r_0=q_0^L$ and
\[
 J_L=h_1\frac{1+r_0}{1-r_0}+\frac{2Lr_0}{(1-r_0)^2},
\]
factorization over coordinates gives the certified choice
\begin{equation}\label{eq:sharpalias}
 e_{ac}=\min\{2M_{ac}T_{ac}(L),\ H^2(J_L^\nu-h_1^\nu)\}.
\end{equation}
The subtracted term is the zero alias. At fixed dimension the second bound is $O(Le^{-\alpha L})$. All constants remain projector-dependent; a numerical certificate requires justified envelopes or channel tails and certified finite eigenvalues.

\begin{corollary}[Sufficient near-injective padding]\label{cor:logpadding}
Let $\Omega\subset[-D,D]^\nu$ satisfy Theorem~\ref{thm:range}. For any $\delta>0$, an integer sequence satisfying
\begin{equation}\label{eq:padding}
 L_R\ge2DR+\left\lceil\frac{1+\delta}{\alpha}\log R\right\rceil
\end{equation}
obeys $R^2|c_{L_R,\Lambda_R}^2-c_{\Lambda_R}^2|\to0$. Hence
\[
 R c_{L_R,\Lambda_R}\longrightarrow
 \sqrt{\lambda_1(-\nabla\cdot(2\Gmin)\nabla,\Omega)}.
\]
Exact finite optimizers transferred to the infinite system have the same coefficient. Approximate designs do so if their certified deficits additionally satisfy $s_R=o(R^{-2})$.
\end{corollary}
\begin{proof}
Here $d_{\Lambda_R}\le2DR$, so $g_R$ is at least the logarithmic term. The wrap error is $O((\log R)R^{-2-2\delta})=o(R^{-2})$; for larger padding use eventual monotonicity of $(g+1)e^{-2\alpha g}$. Since $L_R$ grows at least linearly, the alias and weight errors are exponentially small. Apply \eqref{eq:coststability} and the independently proved infinite-volume range law. For design transfer, $\mu_{L_R,\Lambda_R}\to1$, so $\ell_v$ is bounded away from zero, and \eqref{eq:designcost} gives the same scaled error. Taking square roots is valid for nonnegative costs.
\end{proof}
This is a sufficient schedule, not a proof of necessary or optimal padding. Full-torus support can be injective with $g=1$ and still have zero finite leakage; its tail error need not be small. At fixed support, the estimates also give exponential convergence, with a possible polynomial prefactor absorbed by a slightly smaller exponential rate.

\subsection{A stronger certificate for shared coefficients}
Let $U_L=\sum_{ac}W^L_{ac}$ and let $\widetilde U_L$ periodize $U$. Both have total mass one, even when a sampled orbital weight vanishes. Choose
\[
 \begin{aligned}
 E&\ge\|U_L-\widetilde U_L\|_1,\qquad
 \epsilon_{\mathrm{sc}}=2E+\beta_{\mathrm{sc}}(g),\\
 \beta_{\mathrm{sc}}(g)&=\sum_{\|t\|_\infty\ge g}C_{\mathrm{sc}}(t).
 \end{aligned}
\]
\begin{proposition}[Unit-mass scalar certificate]\label{prop:scalarcertificate}
Assume $\Lambda$ is nonempty and finite, its residues modulo $L$ are distinct, and $\|r-r'+Lz\|_\infty\ge g\ge1$ for all $r,r'\in\Lambda$ and $z\in\Z^\nu\setminus\{0\}$. For shared coefficients, $A_{\mathrm{sc},L}=A_{\mathrm{sc}}=\sum_rv(r)^2$ and
\begin{align}
 |B_{\mathrm{sc},L}-B_{\mathrm{sc}}|&\le\epsilon_{\mathrm{sc}}A_{\mathrm{sc}},\nonumber\\
 \max\{m^{-2},\mu_{\mathrm{sc},L}-\epsilon_{\mathrm{sc}}\}
 &\le\mu_{\mathrm{sc}}\le
 \min\{1,\mu_{\mathrm{sc},L}+\epsilon_{\mathrm{sc}}\}.\label{eq:scalarcertificate}
\end{align}
No $\eta<1$ or positive sampled-weight premise is needed. The cost error is at most $m^4\epsilon_{\mathrm{sc}}$. A finite design with $q_L>\epsilon_{\mathrm{sc}}$ and deficit at most $s$ has excess infinite squared cost at most
\[
 \frac{m^2(2\epsilon_{\mathrm{sc}}+s)}{q_L-\epsilon_{\mathrm{sc}}}.
\]
\end{proposition}
\begin{proof}
Exact normalization uses both unit total orbital weights. Since both scalar kernels have $\ell^1$ norm one, Young's inequality bounds their correlation difference by $2E$, without an $E^2$ term. The same injective row/wrap proof gives the form estimate. The onsite trial uses $U_L(0)\ge\sum_a(p_a^L)^2\ge1/m$, which still holds with zero weights. Rayleigh maximization and the reciprocal identity give the remaining conclusions.
\end{proof}
For comparison with the channelwise certificate, choose $E=\sum_{ac}e_{ac}$ or a tighter certified aggregate bound. Then $E\le\sum_aE_a\le e\sum_ap_a=e$; also $\beta_{\mathrm{sc}}\le\beta$. The first comparison need not hold for an arbitrarily loose certified $E$. Choosing these decaying bounds from the sharper analytic tails, padding \eqref{eq:padding} also preserves the shared-profile coefficient $2G$, with the same $o(R^{-2})$ deficit condition for approximate designs.

\section{Topology and the order of limits}\label{sec:topology}
In two dimensions, let $C$ be the Chern number and $g_b,F_b$ the local quantum metric and Berry curvature in an embedding $b$. Positivity of the quantum geometric tensor gives $\det g_b\ge F_b^2/4$~\cite{roy}. The Minkowski determinant inequality and integration imply
\begin{equation}\label{eq:topmetric}
\sqrt{\det G_b}\ge\langle\sqrt{\det g_b}\rangle
\ge\tfrac12\langle|F_b|\rangle\ge\frac{|C|}{4\pi}.
\end{equation}
Angle brackets denote normalized Brillouin averages. Embedding changes alter the curvature by derivatives of periodic orbital weights, so its integral is unchanged, also with the twisted identifications for noninteger $b$. Thus \eqref{eq:topmetric} applies to $G_{\min}$.

Under $x=D^{1/2}z$, the operator $-\nabla\cdot D\nabla$ becomes $-\Delta$ and the domain area becomes $|\Omega|/\sqrt{\det D}$. The classical Faber--Krahn inequality~\cite{brasco} gives the following application.
\begin{corollary}[Fixed-band topological coefficient]\label{cor:topology}
In the two-dimensional setting of Theorem~\ref{thm:range},
\begin{equation}\label{eq:topbound}
\lim_{R\to\infty}R c_R\ge
j_{0,1}\sqrt{\frac{|C|}{2|\Omega|}},
\end{equation}
where $j_{0,1}$ is the first positive zero of $J_0$.
\end{corollary}
Indeed, the squared coefficient is at least $\pi j_{0,1}^2\sqrt{\det D}/|\Omega|$, and $D=2G_{\min}$. At fixed $D$ and area, the continuum minimizing domain is an ellipse obtained from a disk by $D^{1/2}$. Its envelope is the first Dirichlet eigenfunction. No saturation of the quantum-geometric inequality by arbitrary bands is implied.

\subsection{A connected fixed-gap filtering family}\label{sec:filter}
The limit in \eqref{eq:topbound} cannot be exchanged with optimization over all analytic Chern projectors. Define the mass-minus-one Qi--Wu--Zhang lower band~\cite{qwz} by
\begin{equation}\label{eq:QWZ}
\begin{aligned}
d(k)&=(\sin k_x,\sin k_y,-1+\cos k_x+\cos k_y),\\
P_0(k)&=\tfrac12[I-d(k)\cdot\sigma/|d(k)|].
\end{aligned}
\end{equation}
It has $|C|=1$: the normalized $d$ map has one preimage of the north pole, at zero, with nonsingular positively oriented $(d_x,d_y)$ derivative. The lower-band sign depends on the curvature convention but its absolute degree is one. Moreover $|d|^2=1+2(1-\cos k_x)(1-\cos k_y)\ge1$.

For $\varepsilon>0$ put
\begin{equation}\label{eq:filter}
F_\varepsilon=\operatorname{diag}(1,\varepsilon),\qquad
P_\varepsilon(k)=\frac{F_\varepsilon P_0(k)F_\varepsilon}
{\tr(F_\varepsilon^2P_0(k))}.
\end{equation}
This is a periodic analytic rank-one projector at every fixed $\varepsilon$. Invertible filtering preserves the eigenline bundle and its Chern number. Lemma~\ref{lem:connectedfilter}, proved in Appendix~\ref{app:filter}, ensures full graph connectivity for every sufficiently small positive $\varepsilon$.

Define the Brillouin-averaged first-orbital weight by
\begin{equation}\label{eq:filterweight}
p_\varepsilon=\int_{\T^2}[P_\varepsilon(k)]_{11}
\frac{\dd k}{(2\pi)^2}.
\end{equation}
It is the real-space zero coefficient, not $[P_\varepsilon(k=0)]_{11}$, which is zero. The integrand tends to one except at the unique zero of $[P_0(k)]_{11}$, hence $p_\varepsilon\to1$ by dominated convergence. For the onsite interaction $v_{11}(0)=1$, all other coefficients zero, \eqref{eq:AB} gives
\begin{equation}\label{eq:onsite}
\begin{aligned}
A_\varepsilon&=p_\varepsilon^2,\qquad
B_\varepsilon=\sum_x|(P_\varepsilon)_{11}(x)|^4
\ge p_\varepsilon^4,\\
c_{\rm onsite}(P_\varepsilon)^2
&\le p_\varepsilon^{-2}-1\longrightarrow0,\qquad
B_\varepsilon\longrightarrow1.
\end{aligned}
\end{equation}
The upper bound $B_\varepsilon\le A_\varepsilon$ supplies the last limit. Thus the retained action does not disappear in this norm.

The flattened Hamiltonian $h_\varepsilon=I-2P_\varepsilon$ has gap two. Its locality scale need not remain uniform. For any finite support containing zero, the allowed onsite choice proves that the infimum of $c_\Lambda$ over this connected $|C|=1$ family is zero. In particular,
\begin{equation}\label{eq:limits}
\begin{aligned}
\lim_{R\to\infty}R\inf_{P\in\mathcal C}c_R(P,\Omega)&=0,\\
\inf_{P\in\mathcal C}\lim_{R\to\infty}R c_R(P,\Omega)
&\ge\frac{j_{0,1}}{\sqrt{2|\Omega|}},
\end{aligned}
\end{equation}
where $\mathcal C$ is the class of analytic connected rank-one bands with $|C|=1$. This is a failure of a Chern-and-gap-only fixed-range floor in a varying-locality class. It is not an operator-norm counterexample or a statement about a uniformly local class.

\section{A single excluded particle in finite geometry}\label{sec:channel}
We now change limits and norms. The physical one-particle space is $\C^M$ with fixed finite $M$, $P$ is a fixed orthogonal projector, and its active overlap graph is connected. Let $E=\Ran P$. For a nonempty fixed-$n$ bosonic or fermionic retained sector let $Q_n$ be its projector, and let $\Pi_{1,n}$ project onto states with exactly one particle in $E^\perp$. For a Hermitian physical occupation-diagonal $V$, define
\begin{equation}\label{eq:channeldefs}
\begin{aligned}
H_n&=Q_nVQ_n,&L_{1,n}&=\Pi_{1,n}VQ_n,\\
A_i&=Q_nn_iQ_n,&B_i&=\Pi_{1,n}n_iQ_n.
\end{aligned}
\end{equation}
\begin{theorem}[Single-channel rigidity]\label{thm:channel}
In this finite setting, $L_{1,n}=0$ implies $H_n=c_nI$ on the retained sector. No assumption on the channels with two or more excluded particles is needed.
\end{theorem}
\begin{proof}
An occupation $n_i$ is one-body and can eject at most one retained particle. Therefore $(1-Q_n)n_iQ_n=B_i$. Compressing $[V,n_i]=0$ gives
\begin{equation}\label{eq:channelidentity}
[H_n,A_i]=B_i^*L_{1,n}-L_{1,n}^*B_i.
\end{equation}
Also $A_i=d\Gamma(|P i\rangle\langle P i|)$. The connected spanning frame $\{P|i\rangle\}$ generates the full one-particle Lie algebra; its fixed-number symmetric and exterior representations are irreducible~\cite{oszmaniec}. Appendix~\ref{app:algebra} records the rank-one argument. If $L_{1,n}=0$, \eqref{eq:channelidentity} makes $H_n$ commute with this representation, so it is scalar.
\end{proof}
In particular, total sector invariance implies scalar retained action. Disconnected projector components allow functions of their particle counts. The centers of the component unitary groups distinguish those count sectors. These are standard commutant consequences; the channel restriction in \eqref{eq:channelidentity} is the point used here.

For retained dimension greater than one, define
\begin{equation}\label{eq:kappa}
\begin{aligned}
\gamma(P,n)&=\min_{\substack{X=X^*,\ \tr X=0\\\norm{X}_{\HS}=1}}
\sum_i\norm{[X,A_i]}_{\HS}^2>0,\\
\kappa(P,n)&=\frac{\sqrt{\gamma(P,n)}}{2\sqrt{\sum_i\norm{B_i}_{\op}^2}}.
\end{aligned}
\end{equation}
The denominator is positive. If every $B_i$ vanished, each one-particle cross block $(1-P)|i\rangle\langle i|P$ would vanish: test a condensate in the direction $P|i\rangle$ for bosons, or an occupied wedge containing that direction for fermions. A nonzero cross block produces a nonzero one-excluded-particle component in either case. Thus $P$ would commute with every site projector and be coordinate diagonal, contradicting a connected active graph when the retained sector has dimension greater than one. Applying the triangle inequality to \eqref{eq:channelidentity} gives
\begin{equation}\label{eq:quantchannel}
\begin{gathered}
\norm{L_{1,n}}_{\HS}\ge\kappa(P,n)\norm{H_n^0}_{\HS},\\
H_n^0=H_n-\frac{\tr H_n}{\dim Q_n}I.
\end{gathered}
\end{equation}
The constant depends on the finite geometry and on $n$.

\subsection{Pure-order bosonic amplification}\label{sec:bosons}
Let $k$ be a positive integer and $W_k$ a fixed Hermitian physical occupation-diagonal operator on $\Sym^k\C^M$. In the notation of \eqref{eq:channeldefs}, now set
\begin{equation}\label{eq:kbodydefs}
H_k=Q_kW_kQ_k,\qquad L_{1,k}=\Pi_{1,k}W_kQ_k.
\end{equation}
For $N\ge k$ use its pure $k$-body lift
\begin{equation}\label{eq:lift}
V_N=\sum_{\substack{A\subset\{1,\ldots,N\}\\|A|=k}}(W_k)_A.
\end{equation}
The embedding in the symmetric tensor space is understood in this first-quantized formula. No terms of other body orders or $N$-dependent rescaling are included. For a unit $\phi\in E$, set
\begin{equation}\label{eq:eta}
\eta_k(\phi)=(1-P)(I\otimes\langle\phi|^{\otimes(k-1)})W_k|\phi\rangle^{\otimes k}.
\end{equation}
If $\chi\in E^\perp$ is unit, write $|\chi;\phi^{N-1}\rangle$ for the normalized symmetric state with one $\chi$. Direct subset counting gives
\begin{equation}\label{eq:condensate}
\langle\chi;\phi^{N-1}|V_N|\phi^N\rangle
=\sqrt N\binom{N-1}{k-1}\langle\chi|\eta_k(\phi)\rangle.
\end{equation}
Each subset contributes $k$ possible placements of the excluded particle and the final state contributes $N^{-1/2}$, so $k\binom Nk/\sqrt N=\sqrt N\binom{N-1}{k-1}$.

\begin{theorem}[Finite-geometry condensate witness]\label{thm:bosons}
Assume the finite connected setting above, $d=\dim E\ge2$, and $H_k^0\ne0$. At fixed $M,P,k,W_k$, for every $N\ge k$,
\begin{equation}\label{eq:bosonbound}
\begin{aligned}
\norm{(1-Q_N)V_NQ_N}_{\op}
\ge{}&\frac{\sqrt N\prod_{j=1}^{k-1}(N-j)}{\sqrt{(d)_{2k-1}}}\\
&\times\kappa(P,k)\norm{H_k^0}_{\HS},
\end{aligned}
\end{equation}
where $(d)_r=d(d+1)\cdots(d+r-1)$. At least one condensate and one single-excluded-particle final state witness this bound.
\end{theorem}
\begin{proof}
The polynomial $\eta_k(\phi)$ has degrees $k$ in $\phi$ and $k-1$ in $\bar\phi$. Its symmetric coefficients are the one-excluded-particle matrix elements. Vanishing on the complex unit sphere implies vanishing everywhere by homogeneity, hence coefficientwise vanishing by polynomial polarization. Therefore nonscalar $H_k$ forces a nonzero contraction by Theorem~\ref{thm:channel}.

For the quantitative statement, the complex-sphere moment computation in Appendix~\ref{app:haar} gives
\begin{equation}\label{eq:etaquant}
\max_{\norm{\phi}=1}\norm{\eta_k(\phi)}
\ge\frac{(k-1)!}{\sqrt{(d)_{2k-1}}}\norm{L_{1,k}}_{\HS}.
\end{equation}
Choose a maximizing $\phi$ and $\chi$ parallel to its nonzero $\eta_k(\phi)$. Combine \eqref{eq:condensate}, \eqref{eq:etaquant}, and \eqref{eq:quantchannel}.
\end{proof}
The growth in \eqref{eq:bosonbound} is $N^{k-1/2}$, as illustrated by the exact combinatorial factor in Fig.~\ref{fig:boson}. This is an absolute instantaneous coupling at fixed physical geometry and fixed coupling. It does not assert increasing leakage relative to interaction energy, leakage for every state, fixed-density behavior, or a volume-uniform lower constant.
\begin{figure}[tb]
\centering\includegraphics[width=\columnwidth]{bosonic_factor.pdf}
\caption{The exact $N$-dependent factor in \eqref{eq:bosonbound}, divided by its leading power $N^{k-1/2}$. Geometry, the retained interaction, and $(d)_{2k-1}^{-1/2}$ are not included. The curves show finite-$N$ Bose combinatorics, not measured leakage or a state-independent bound.}\label{fig:boson}
\end{figure}

\subsection{Hartree scope and a pair-only control}\label{sec:hartree}
For a pure interaction, $\eta_k$ is the excluded component of the Hartree force, up to the conventional derivative factor. If the kinetic term preserves $E$, invariance of the Hartree mode space for every initial amplitude in $E$ requires $\eta_k\equiv0$ and hence scalar $H_k$. This is a whole-mode-space assertion, not an exclusion of selected nonlinear stationary states. Dark-observable-algebra criteria such as those of Wu and Pang~\cite{wu} impose a different invariance condition.

Conversely, a scalar retained interaction need not eliminate pair leakage. Let $U$ be a real $2\times2$ rotation with all entries nonzero and set
\begin{equation}\label{eq:control}
E=\{(x,Ux)/\sqrt2:x\in\C^2\},\quad
D_0=\operatorname{diag}(1,1,-1,-1).
\end{equation}
The projector has a connected bipartite overlap graph. Since $PD_0P=0$ and $D_0^2=I$, $D_0$ maps $E$ unitarily to $E^\perp$. The physical diagonal pair interaction $W_2=D_0\otimes D_0$ therefore has $H_2=0$ and $L_{1,2}=0$, while mapping every retained pair into the two-excluded-particle sector. The Hartree contraction vanishes because $\langle\phi,D_0\phi\rangle=0$. This illustrates the logical limit of the single-channel theorem; classical/quantum caging distinctions already have precedents~\cite{danieli}.

\section{What the bounds measure}\label{sec:discussion}
The large-range result optimizes all orbital coefficients in the distinguishable-pair model. Section~\ref{sec:shared} treats the precise equal-cell-displacement shared-profile restriction. Other channel restrictions, exchange symmetry, scalar-subtracted denominators and operator-norm objectives change the problem and are not classified here. No identical-particle version of the full range optimizer follows by dropping exchange terms. Although the onsite filtering identity also has an identical-boson realization with unit onsite pair energy, the range theorem itself has not used that extension.

The two main limits are distinct. Theorem~\ref{thm:range} takes an infinite-volume per-cell trace and then increases support at fixed $P$. Theorem~\ref{thm:bosons} fixes finite physical dimension and increases boson number. Its constants can deteriorate as the geometry changes. Mixed body orders can cancel contractions in ways not classified here. Neither theorem is a statement about generic many-body states or special low-energy subspaces.

Zheng~\cite{zheng} bounds the operator-norm deviation of exact projected-density algebras and separately assumes a quasi-local microscopic projection error in Section 4. The relevant scale is off-diagonal coupling relative to the gap, rather than bandwidth alone. That conditional many-body comparison and the present support-constrained two-particle Hilbert--Schmidt optimum concern different hypotheses and observables. A flat one-particle band therefore remains compatible with interaction-induced coupling $L$.

The proof gives a design prescription: compute the weighted overlap kernel and solve its finite-support eigenproblem. For large support at fixed band, the first Dirichlet envelope with relative orbital shifts $b_a-b_b$ supplies the continuum design. The coefficient is intrinsic to the fixed projector after embedding relaxation. Topology and a fixed one-particle gap alone do not make the onset of this asymptotic law uniform over changing microscopic locality scales.

The finite certificates turn a sampled support eigenproblem into a bounded infinite-volume design claim only when the tails and eigenvalues are certified. A sufficient logarithmic padding schedule preserves the established continuum coefficient, but does not prove optimal padding. Approximate optimizers need an $o(R^{-2})$ Rayleigh deficit for that scaled conclusion. Full-torus identity interactions and orbital relabeling controls show why limit order and the admissible interaction family must remain explicit.

The specific contribution is the source-model optimization, the constrained-control comparison and its finite realization, not a new general overlap, quantum-metric or Fourier-aliasing mechanism. Exact diagnostics and finite Lean joins are summarized in Appendix~\ref{app:verification}. Uniform changing-projector results, necessary padding, general channel constraints and end-to-end continuum formalization remain outside the claims.

\appendix
\section{Connectedness of the filtered QWZ family}\label{app:filter}
\begin{lemma}[Small positive filters]\label{lem:connectedfilter}
For the lower-band and orbital convention in \eqref{eq:QWZ}--\eqref{eq:filter}, there is $\varepsilon_0>0$ such that, for every $0<\varepsilon<\varepsilon_0$, both $(P_\varepsilon)_{11}(e_x)$ and $(P_\varepsilon)_{11}(e_y)$ are strictly negative real numbers. The full physical overlap graph is connected.
\end{lemma}
\begin{proof}
Let $a(k)=(P_0)_{11}(k)=[1-d_z(k)/|d(k)|]/2$. Its only zero on the torus is $k=0$: both sines must vanish and $d_z$ must be positive, which singles out this point. Near zero,
\begin{equation}\label{eq:alocal}
a(k)=\frac{\sin^2 k_x+\sin^2 k_y}{2|d(k)|(|d(k)|+d_z(k))},
\qquad\frac{a(k)}{|k|^2}\longrightarrow\frac14.
\end{equation}
Choose $0<\delta<\pi/3$ and positive $c_1,c_2$ such that, on $B_\delta$, $c_1|k|^2\le a(k)\le c_2|k|^2$ and $1-a(k)\ge1/2$. On the compact complement let $a_\delta=\min a>0$. Write
\begin{equation}\label{eq:bfilter}
b_\varepsilon(k)=1-(P_\varepsilon)_{11}(k)
=\frac{\varepsilon^2(1-a(k))}{a(k)+\varepsilon^2(1-a(k))}.
\end{equation}
It is nonnegative and even in each coordinate. Its normalized integral outside the disk is at most $\varepsilon^2/a_\delta$. For $\varepsilon\le|k|\le\delta$,
\begin{equation}\label{eq:annulus}
b_\varepsilon(k)\ge\frac{\varepsilon^2}{2(c_2+1)|k|^2},\qquad
\int_{B_\delta}b_\varepsilon\frac{\dd k}{(2\pi)^2}
\ge\frac{\varepsilon^2\log(\delta/\varepsilon)}{4\pi(c_2+1)}.
\end{equation}
Both coordinate cosines exceed $1/2$ on the disk and are at least $-1$ elsewhere. Thus, for $j=x,y$,
\begin{equation}\label{eq:cosine}
\int b_\varepsilon\cos k_j\frac{\dd k}{(2\pi)^2}
\ge\varepsilon^2\left[\frac{\log(\delta/\varepsilon)}{8\pi(c_2+1)}-\frac1{a_\delta}\right]>0
\end{equation}
if, for example, $0<\varepsilon<\delta\exp[-8\pi(c_2+1)/a_\delta-1]$. The constant function has zero Fourier coefficient at $e_j$, and evenness removes the sine part. Hence $(P_\varepsilon)_{11}(e_j)$ is the negative of \eqref{eq:cosine}.

These two edges connect all first-orbital cells. The off-diagonal function $\varepsilon(P_0)_{12}/[a+\varepsilon^2(1-a)]$ is not identically zero, so at least one of its Fourier coefficients is nonzero. Translation invariance translates that edge to attach every second-orbital cell to the first component. This proves full connectivity. No uniform locality estimate or practical optimized threshold is used.
\end{proof}

\section{The finite connected-frame argument}\label{app:algebra}
Normalize the nonzero projected site vectors as $u_i$, and set $p_i=|u_i\rangle\langle u_i|$. For $c=\langle u_i,u_j\rangle\ne0$,
\begin{equation}\label{eq:brackets}
\begin{aligned}
[p_i,p_j]&=c|u_i\rangle\langle u_j|-\bar c|u_j\rangle\langle u_i|,\\
[p_i,[p_i,p_j]]&=c|u_i\rangle\langle u_j|+\bar c|u_j\rangle\langle u_i|\\
&\quad-2|c|^2p_i.
\end{aligned}
\end{equation}
Thus the complex Lie algebra contains both oriented edge operators, including the trivial case of proportional vectors. Commuting successive edge operators propagates along paths:
\begin{equation}\label{eq:pathbracket}
[|u_i\rangle\langle u_j|,|u_j\rangle\langle u_l|]
=|u_i\rangle\langle u_l|-\langle u_l,u_i\rangle p_j.
\end{equation}
Connectedness and the spanning property generate $\mathfrak{gl}(E)$. Its fixed-$n$ symmetric and nonempty exterior powers are irreducible: commuting with all orthonormal mode occupations makes an operator diagonal in the occupation basis, and commuting with all mode transfers equates all diagonal entries. This gives the scalar conclusion used in Theorem~\ref{thm:channel}. Compactness of the traceless Hermitian unit sphere then gives $\gamma(P,n)>0$ in \eqref{eq:kappa}. Empty or one-dimensional sectors have no nontrivial traceless assertion and are excluded there.

\section{Haar moment normalization}\label{app:haar}
Choose orthonormal retained and excluded bases. In ordered retained indices let
\begin{equation}\label{eq:tensor}
(\eta_k(\phi))_a=\sum_{B,C}t_{a;B,C}\,\bar\phi_B\phi_C,
\end{equation}
where $B$ has length $k-1$, $C$ has length $k$, and $t$ is symmetric within each group. The normalized one-excluded-particle embedding sums over its $k$ possible tensor slots. Therefore
\begin{equation}\label{eq:tensornorm}
\norm{L_{1,k}}_{\HS}^2=k\norm{t}_F^2.
\end{equation}
Ordered tensor indices cause no extra symmetric-space multiplicity: the tensor is already projected onto the symmetric groups on both its retained input and output.

Normalized Haar measure on the unit sphere in $\C^d$ obeys
\begin{equation}\label{eq:moment}
\int\phi_{i_1}\cdots\phi_{i_s}\bar\phi_{j_1}\cdots\bar\phi_{j_s}\,\dd\phi
=\frac{\sum_{\sigma\in S_s}\prod_{l=1}^s\delta_{i_lj_{\sigma(l)}}}{(d)_s}.
\end{equation}
This follows from a standard complex Gaussian, Wick pairing, and its radial moment $\mathbb E|g|^{2s}=(d)_s$. Apply it at $s=2k-1$ to \eqref{eq:tensor}. Group the pairings by the number $r$ of contractions internal to each tensor. If $\tr^r t$ contracts $r$ indices from $B$ with $r$ from $C$, the result is
\begin{equation}\label{eq:haarsum}
\int\norm{\eta_k(\phi)}^2\,\dd\phi
=\frac1{(d)_{2k-1}}
\sum_{r=0}^{k-1}\alpha_{k,r}\norm{\tr^r t}_F^2,
\end{equation}
with
\begin{equation}\label{eq:haarcoeff}
\begin{aligned}
\alpha_{k,r}
&=\left[\binom{k}{r}\binom{k-1}{r}r!\right]^2
(k-r)!(k-1-r)!\\
&=\frac{[k!(k-1)!]^2}{(r!)^2(k-r)!(k-1-r)!}.
\end{aligned}
\end{equation}
Indeed, the internal choices in each tensor number $\binom{k}{r}\binom{k-1}{r}r!$. The remaining cross-pairings number $(k-r)!(k-1-r)!$. Squaring the internal-choice count and multiplying by the cross-pairing count gives \eqref{eq:haarcoeff}. Every term is a squared contraction norm, so retaining $r=0$ and using \eqref{eq:tensornorm} gives
\begin{equation}\label{eq:haarbound}
\int\norm{\eta_k(\phi)}^2\,\dd\phi
\ge\frac{[(k-1)!]^2}{(d)_{2k-1}}\norm{L_{1,k}}_{\HS}^2.
\end{equation}
The maximum is at least the average, proving \eqref{eq:etaquant}.

\section{Exact certificates and formal scope}\label{app:verification}
The accompanying private reproducibility package separates analytic proofs, exact finite calculations, and accepted Lean declarations. No numerical test is used to establish the continuum limits, and no module-count total is presented as a proof of the full physical theorem.

\subsection{Exact infinite-range examples}
For the Blaschke family \eqref{eq:blaschke}, all Fourier coefficients and required correlation sums are rational when $a$ is rational. Each squared off-diagonal channel has mass $a^2/4$ at zero and $(1-a^2)^2a^{2(n-1)}/4$ on one half-line. Geometric summation therefore gives exact entries of both infinite-support-compressed and sampled matrices. The amplitude envelope may be taken as
\[
 e^{-\alpha}=a,\qquad H=\max\{1/2,(1-a^2)/(2a)\}.
\]
Rational threshold bisection tests positive definiteness of $zI-K$ by exact LDL pivots. A positive-definite test gives a strict upper bound on $\lambda_{\max}$; failure gives a lower bound. Fourteen bisections are used in the free-control checker and thirteen in the shared-control checker. The endpoint tests have no floating-point tolerance. Exact fractions, rather than their display decimals, are authoritative in the supplied receipts.

For $\Lambda=\{-2,-1,0,1,2\}$, the resulting certified infinite-volume squared-cost intervals are
\begin{align}
 a=1/3:\quad c_\Lambda^2&\in[0.054185,0.055049],\nonumber\\
 c_{\mathrm{sc},\Lambda}^2&\in[0.153792,0.153976],\label{eq:exactcert13}\\
 a=1/2:\quad c_\Lambda^2&\in[0.106585,0.109644],\nonumber\\
 c_{\mathrm{sc},\Lambda}^2&\in[0.177116,0.177415].\label{eq:exactcert12}
\end{align}
The free and shared intervals use $L=12$ at $a=1/3$ and $L=16$ at $a=1/2$. Endpoints here are rounded outward to six decimal places. Independent direct finite-support spectral brackets give squared-cost ratios approximately $2.811$--$2.821$ and $1.637$--$1.641$, respectively, distinct from the limiting ratios $5$ and $5/2$.

The support-uniform producer suite records 3,635 exact rational assertions across five cases; its independently written finite-range critic suite records 3,592 assertions across 93 support/torus cases. The shared-control producer suite records 211 assertions, disclosing its reuse of earlier correlation/LDL helpers. Its independently written suite records 791 assertions, including unequal-weight and two-dimensional checks. These counts are separate diagnostic summaries, not a cumulative measure of theorem coverage.

\subsection{Controls that detect missing hypotheses}
For $u(k)=((1+e^{ik})/2,(1-e^{ik})/2)^T$, the exact Fourier matrices are
\[
 P(0)=I_2/2,\quad
 P(1)=\tfrac14\begin{pmatrix}1&-1\\1&-1\end{pmatrix},\quad
 P(-1)=\tfrac14\begin{pmatrix}1&1\\-1&-1\end{pmatrix}.
\]
For onsite relative support, the normalized pair kernel is $(8I_4+J_4)/32$ in infinite volume, with top eigenvalue $3/8$. At $L=2$, amplitude cancellation instead gives $K=I_4/2$. Incorrectly periodizing squared amplitudes gives $I_4/4+J_4/16$: its top eigenvalue is also $1/2$, but its single-channel Rayleigh value $5/16$ differs from the correct $1/2$. A top-eigenvalue comparison alone would miss the error. The earlier finite-volume checker also directly matches all 36 ordered configurations at $L=3$: for signed onsite coefficients $(1,-2,3,5)$ it obtains $A_3=39/4$, $B_3=361/128$, and leakage squared per cell $887/128$.

At $L=1$ the same connected infinite-band example has sampled projector $\operatorname{diag}(1,0)$ and $\eta=1$. The scalar kernels nevertheless have $E=0$, while $\mu_{\mathrm{sc}}=3/8$, $\mu_{\mathrm{sc},L}=1$ and $\beta_{\mathrm{sc}}(1)=5/8$. Proposition~\ref{prop:scalarcertificate} remains valid. This is an applicability test, not a small-error continuum approximation.

A full-torus test detects omission of the wrap tail: in the Blaschke family at $a=1/100$, $L=7$, the relative form error is about $0.10715$, whereas the false alias-only budget is below $2.1\times10^{-6}$. Separate controls reject noninjective support, an embedding-invariant interpretation of the raw-metric penalty, and extension of the positive free-control coefficient to a disconnected shifted-dimer graph.

\subsection{Machine-checked statements and missing joins}
The new support-uniform companion contains one mathematical module with 23 accepted conditional finite-sum/scalar theorems. It proves the symmetric weighted-row-to-quadratic-form implication and the stated normalization, Rayleigh, interval and reciprocal-cost consequences, with explicit attainment and lower-bound premises. The row estimates' derivation from a projector is not built into that module.

A second mathematical module contains 19 new finite-sum bridge lemmas and imports those 23 rather than recounting them. It proves shared incoming normalization (allowing zero orbital weights), the four-orbital correlation and retained-form reduction, finite-group mass and $\ell^1$ estimates, the unit-mass $2E$ alias bound, channel aggregation, restriction along an explicitly injective map, and the joined row/form certificate with a supplied wrap bound. Constrained-optimum ordering still assumes an embedding, global upper bound and an attaining point.

Both new modules were compiled with Lean 4.35.0-rc4 and the recorded Mathlib commit. All theorem-specific axiom audits contain only \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}; separate false-theorem controls were rejected. The package records exact source/object hashes, commands, dependency pins and failed preliminary probes separately from the accepted final checks. It does not claim a clean-machine dependency build.

An earlier, separately retained module has 24 historical finite-configuration/conditional theorems, compiled in Lean 4.35.0 with a different Mathlib pin. It was not rebuilt by the new campaign. Its coordinate-support optimization does not itself implement translation-shared relative support or prove spectral attainment. These historical and new receipts must not be combined into an end-to-end formalization claim.

No supplied Lean module constructs the analytic Bloch projector or its Fourier periodization, proves the infinite trace/sum interchange, establishes the geometric wrap-tail bound, supplies physical spectral attainment or the orbital $m^{-2}$ estimate, derives either $2G$ or $2\Gmin$, proves the directional-width or continuum limit, or verifies the topology, channel-rigidity and bosonic theorems. Those parts are the ordinary mathematical arguments in this manuscript. Formal algebra, independent source review, exact finite tests and full-paper criticism have different evidential roles.

\end{document}